\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,headheight=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[hidelinks,allcolors=black,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Exact Zero-Error Capacity and Strict Client Separation for Nonlinear Homomorphic Secret Sharing of Bitwise AND},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Zero-error download with independent input encoders},
  pdfkeywords={homomorphic secret sharing, bitwise AND, zero error, download rate}
}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_2}
\newcommand{\V}{V_\ell}
\newcommand{\ones}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\Dl}{D_{\mathrm{bin}}}
\newcommand{\AND}{\mathbin{\wedge}}
\newcommand{\Cone}{C_{\text{1-client}}}
\newcommand{\Ctwo}{C_{\text{2-client}}}
\newcommand{\Cb}{C_{\text{bit}}}
\newcommand{\Field}{\mathbb F}
\newcommand{\wt}{\operatorname{wt}}

\title{Exact Zero-Error Capacity and Strict Client Separation for Nonlinear Homomorphic Secret Sharing of Bitwise AND}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
\and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
A single client can compute the bitwise AND of two vectors before
sharing the result. How much more must a decoder download when
two clients share the vectors independently? Suppose each of
\(s\) servers receives shares from both clients and any \(t\)
servers learn nothing about the inputs.
For every \(1\le t<s\), we bound the zero-error rate in ANDs per
downloaded bit by \((1-t/s)/\log_2(1+2^{1/g})\), where
\(g=\lceil(s-t)/t\rceil\). This is strictly below the one-client
capacity \(1-t/s\), even with arbitrary nonlinear operations and a
decoder allowed to learn more than the AND.

With the first vector set to all ones, decoding distinguishes every
second vector. Changing the first vector makes the output constant on
a large subset. We compare each private group's entire reply map on
that subset. In the other direction, independent signs on prime-field
coordinates of a ternary sharing give rate \((1-t/s)/\log_2 3\).
This is the exact capacity for \(1\le t<s\le2t\), even with separate
encoders for individual bits and a transcript simulable from the output.
For three servers and privacy against one, we achieve six ANDs in
15 bits, or 17 bits using only bounded fair coins and XOR after
unpacking. We prove finite lower bounds for two ANDs with arbitrary
decoding and for three with decoding in a group of order eight.
\end{abstract}

\section{The client boundary}

When one client holds both vectors, it can share their AND in place
of the two operands. Separate clients have to leave the multiplication
to the servers and the decoder. Each server still sees shares from both
clients. Can it use that access to make up for the lost preprocessing?
In homomorphic secret sharing (HSS), we show that the answer is no at
every privacy threshold.

\subsection{Model and rates}

Fix integers \(1\le t<s\) and \(\ell\ge1\).
Write \([s]=\{1,\ldots,s\}\), \(\V=\F^\ell\), and \(\ones\) for
the all-ones vector. The target \(z=x\AND y\) is the coordinatewise
product of \(x,y\in\V\). All logarithms have base two. In the two-client model,
\[
 X=(X_i)_{i\in[s]}=\mathsf{Share}_X(x;R_X),\qquad
 Y=(Y_i)_{i\in[s]}=\mathsf{Share}_Y(y;R_Y).
\]
The private tapes are independent. There is no shared private setup,
interaction between clients, or communication among servers. Server
\(i\) sees \(S_i=(X_i,Y_i)\) and sends
\(M_i=E_i(S_i)\in\bits^{d_i}\) for a fixed public query.
Independent server coins can be included in one client's shares.
We allow arbitrary finite strings as shares, with no size bound.
A public seed can be fixed when the guarantees hold conditional on it.

Perfect \(t\)-privacy means that for every \(A\subseteq[s]\) of size at
most \(t\) the law of \(S_A=(S_i)_{i\in A}\) is the same at all fixed
inputs. Zero error means that a public decoder of the messages alone
satisfies \(D(M_1,\ldots,M_s)=z\) on every supported execution.
All converses also apply to almost-sure correctness with regular
conditional share distributions. For fixed \(\ell\), only finitely
many input pairs need to be coupled.
The rate is
\[
 R=\ell/\sum_{i=1}^s d_i .
\]
Lengths are fixed in advance, including padding. We charge no upload,
randomness or local work. An independent scalar encoder for every bit
means that the \(2\ell\) input bits are shared on separate tapes,
one tape per input bit. A vector encoder may correlate the sharing
of its own coordinates. A single client may instead encode \((x,y)\)
jointly.

Let \(\Cb,\Ctwo,\Cone\) denote the respective suprema of achievable
rates at fixed \((s,t)\). Repeating a finite block with independent
coins preserves its rate, and one can pad a final partial block.
Thus the same suprema describe asymptotic capacities. We always have
\(\Cb\le\Ctwo\le\Cone\). We sometimes impose the additional guarantee
of \emph{output-only transcript privacy}. For a fixed public query,
this means the joint law of all replies depends only on the output. This protects
against the decoder observing the replies alone. We require neither
this guarantee nor independent scalar sharing in the two-client
converse. Our constructions allow reconstruction of the inputs from
the full shares.

\subsection{Main results}

\begin{theorem}[Nonlinear converse and strict client separation]\label{thm:upper}
For every \(1\le t<s\) let \(g=\ceil{(s-t)/t}\). Every zero-error,
perfectly \(t\)-private two-client scheme satisfies
\begin{equation}\label{eq:upper}
 R\ \le\ \Ctwo(s,t)\ \le \frac{1-t/s}{\log_2(1+2^{1/g})}
 \ <\ 1-\frac ts=\Cone(s,t).
\end{equation}
The bound is unconditional and allows arbitrary nonlinear encoders,
server functions and decoders. In particular,
\[
 \Ctwo(3,1)\le \frac{2}{3\log_2(1+\sqrt2)}
             \approx 0.524293 < \frac23 .
\]
\end{theorem}

\begin{samepage}
The affine obstruction and the linear rate comparison below concern
two clients with independent private tapes.\nopagebreak[4]
\begin{theorem}[Achievability and exact capacity]\label{thm:exact}
For every \(1\le t<s\), independent single-bit encoders achieve limiting
rate \((1-t/s)/\log_2 3\) with zero error, perfect \(t\)-privacy and
output-only transcript privacy. In the entire range \(1\le t<s\le 2t\),
\begin{equation}\label{eq:exact}
 \boxed{\displaystyle
 \Cb(s,t)=\Ctwo(s,t)=\frac{1-t/s}{\log_2 3}.}
\end{equation}
In this range even one AND is impossible with binary affine
reconstruction. For \(s=2t+1\) the achieved rate exceeds the optimal
binary linear rate by a factor \((t+1)/\log_2 3=\Theta(t)\).
\end{theorem}
\end{samepage}

\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
\((s,t)\) & One client & Two clients, exact & Rounded value\\
\midrule
\((2,1)\)& \(1/2\)& \(1/(2\log_2 3)\)& \(0.315465\)\\
\((3,2)\)& \(1/3\)& \(1/(3\log_2 3)\)& \(0.210310\)\\
\((4,2)\)& \(1/2\)& \(1/(2\log_2 3)\)& \(0.315465\)\\
\((5,3)\)& \(2/5\)& \(2/(5\log_2 3)\)& \(0.252372\)\\
\bottomrule
\end{tabular}
\end{center}

For \(s>2t\) the two bounds differ. In particular,
\begin{equation}\label{eq:interval}
 \frac{2}{3\log_2 3}\ \le\ \Cb(3,1)\ \le\ \Ctwo(3,1)
 \ \le\ \frac{2}{3\log_2(1+\sqrt2)} .
\end{equation}
The endpoints round to \(0.420620\) and \(0.524293\).
The following three-server costs illustrate both the effect of binary
rounding and the role of the randomness source.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Scheme & Bits for six ANDs & Finite rate & Limiting rate\\
\midrule
Signed ternary & \((5,5,5)\)& \(6/15=0.400000\)
 & \(2/(3\log_2 3)\approx0.420620\)\\
Fair coins, XOR & \((5,6,6)\)& \(6/17\approx0.352941\)
 & \(2/(4+\log_2 3)\approx0.358104\)\\
\bottomrule
\end{tabular}
\end{center}
Both rows allow independent single-bit encoders. The second needs
only a bounded number of fair bits. The first uses uniform trits.
The optimal cost for six gates remains open.

Section~\ref{sec:converse} counts the decoder cells forced by
independent sharing. Section~\ref{sec:one} completes the proof of
Theorem~\ref{thm:upper} by attaining the one-client bound.
In characteristic three the same sharing rule gives the matching
two-client construction for \(s\le2t\) in Section~\ref{sec:signed}.
Section~\ref{sec:binary} shows how to beat \(1/3\) at \((3,1)\)
using only fair coins. Sections~\ref{sec:lower}--\ref{sec:groups}
treat small blocks, and Section~\ref{sec:verification} identifies
which finite bounds require exhaustive computation.

\subsection{Relation to earlier work}

Can three servers compute AND at a rate above \(1/3\) with
zero error? Fosli, Ishai, Kolobov and Wootters
(FIKW) ask this in their full paper~\cite[Section~1.1.3]{FIKW}.
Their Definition~2 shares the scalar inputs separately. Both rows
above meet this requirement. With exponentially small failure
probability, their Corollary~6 and Remark~11 give a rate of about
\(0.376\) for a particular compression method. The signed scheme
exceeds that comparison already at six gates. Both fair-coin rates
lie between \(1/3\) and \(0.376\). For symmetric privacy of
output shares see their Definition~14 and Proposition~4. Our
simulation guarantee concerns one fixed public query.

The signed scheme combines degree-one linear HSS~\cite[Theorem~3]{FIKW}
with the equality test described below. FIKW~\cite[Section~2.2]{FIKW}
review two sharing methods used here. Franklin--Yung packing lets
one field symbol carry several tests. The replicated (CNF) sharing
of Ito, Saito and Nishizeki lets a server multiply pieces of the
two inputs locally. To compress one reply with fair coins, we
give the helpers additional shares of products of masks belonging
to a single scalar encoder.
For degree two the linear rate benchmark is \(1-2t/s\) when
positive, in the setting studied by FIKW and by Blackwell and
Wootters~\cite{FIKW,BW,BWtrade}. Section~\ref{sec:linear} gives
a direct upper bound for binary affine reconstruction even with
arbitrary private encoders.

Jia and Jafar~\cite[Section~2, (2)--(10), Theorem~2 and
Corollary~2]{JJ} also encode the operands separately and treat the
Hadamard product. Their rate divides the entropy of the desired
result by the average download in field symbols as the field grows.
In their additive recovery method~\cite[Section~5.4.1]{JJ}, the
relative cost of indicating which operands vanish tends to zero.
For binary AND, a zero indicator for each input bit costs as much
as the bit itself. Setting the field size to two in that limit
therefore gives no binary capacity formula. Here the target stays
binary and each server has a fixed bit budget, even when it packs
several tests into one extension-field symbol.

\paragraph{What the three-party bound implies.}
In the minimal three-party model, Alice holds \(x\), Bob holds \(y\),
and Charlie receives their messages. In the private simultaneous
messages (PSM) formulation the senders share randomness hidden from
Charlie. For one gate, with a common uniform trit \(u\) and a common
independent uniform sign \(\sigma\), they can send
\[
             u+\sigma(1-x),\qquad u+\sigma(y-1)
             \quad\text{in }\Field_3 .
\]
Equality means AND one. Otherwise the pair is uniform on the six
ordered pairs of distinct trits. Zhao and Sun~\cite[Section~4.2,
Example~7 and Remark~4]{ZS} trace this construction to
Feige, Kilian and Naor~\cite[Appendix~B]{FKN} and discuss its
optimality. The communication lower bound goes back to
CRYPTO 2014~\cite{DPP14}. The journal paper of Data, Prabhakaran
and Prabhakaran~\cite[Remark~1 and Theorem~11]{DPP16} gives
\(\log_2 3\) bits per gate as a lower bound on each link to
Charlie under a full-support input law. Packing the
two strings of trits separately thus gives the known optimal rate
\(1/(2\log_2 3)\approx0.315465\) when only these links are charged.

There is a corresponding HSS bound under two additional hypotheses.
Suppose \(s\le2t\) and the replies have output-only transcript privacy.
We combine the three-party bound with the reverse sampling and
grouping argument of Boyle, Gilboa, Ishai, Lin and
Tessaro~\cite[Section~4.1, Proposition~9 and its extensions]{BGILT}.
For any \(t\)-set \(A\), both \(A\) and \(B=A^c\) are private.
Draw \(Y_A\) and \(X_B\) independently from their input-independent
marginals. Complete \(Y_A\) conditionally for each \(y\) and \(X_B\)
conditionally for each \(x\), keeping the families independent.
The replies on \(A\) now form a map \(a(x)\), those on \(B\) a map
\(b(y)\). At every input pair the two values have the original joint law.

Before receiving the inputs, Alice samples these two finite random
maps and sends them to Bob on their uncharged private link. Only the
senders in this derived protocol share the maps. Alice sends \(a(x)\)
and Bob sends \(b(y)\) to Charlie. Neither sender learns anything
about the other's input. Charlie decodes the AND, and by the extra
privacy assumption his view can be simulated from it. Take independent
copies of a full-support law on a pair of bits, one per gate. The direct-sum bound
in~\cite[Remark~1 and Theorem~11]{DPP16} gives
\(\sum_{i\in B}d_i\ge H(M_B)\ge\ell\log_2 3\) on Bob's link.
Averaging over \(A\) gives \(R\le(1-t/s)/\log_2 3\).

Server privacy alone permits the decoder to learn more. For example,
the first client could append a fresh threshold sharing of \(x\) and
have the servers forward it. The decoder could then recover \(x\)
as well, so the simulation step would fail. When \(s>2t\), the
complement \(B\) may itself be too large to be private. Ordinary
one-way communication gives only \(\ell\) bits, since sending the
operand suffices and the other operand can be all ones.
Our converse instead compares the marginal laws of entire reply
maps, one private group at a time.

For the finite bounds we use the same sampling method on both
input axes. We also include self-contained proofs of the
paired-vector fair-coin construction and the finite three-server
bounds. The independent scalar construction
also works at \(s=2t+1\), where one server compresses its reply
and the other \(2t\) servers cancel the corrections.

\section{Why independent clients cost more}\label{sec:converse}

Fix \(A\subseteq[s]\) with \(|A|=t\). Partition its complement into
\(g=\ceil{(s-t)/t}\) nonempty sets \(B_1,\ldots,B_g\) of at most
\(t\) servers each. For a word \(z\), let \(\wt(z)\) be
its Hamming weight. We compare two experiments whose second inputs
range over the same set
\[
 F_z=\{y\in\V:z\AND y=z\},\qquad |F_z|=2^{\ell-\wt(z)} .
\]
For \(x=\ones\), the decoded outputs on \(F_z\) are all distinct.
For \(x=z\), the decoded outputs all equal \(z\), although the
replies may vary. For example, in~\eqref{eq:trits}, the triples
\((0,2,2)\) and \((0,1,2)\) both decode to \(00\) when \(x=00\).
We adapt the reverse sampling of
Boyle et al.~\cite[Section~4.1]{BGILT} to compare each group's
entire reply map on \(F_z\).

\begin{lemma}[A family of replies]\label{lem:family}
At any fixed \(x\) we can realize the replies for all \(y\in\V\) as
\[
                 a,\quad p_1(y),\ldots,p_g(y)
\]
in the order \(A,B_1,\ldots,B_g\). Each entry has its correct law.
The marginal law of \(a\) and the marginal law of each entire random
function \(p_j\) are separately independent of \(x\).
\end{lemma}
\begin{proof}
Sample \(Y_A\) once from its common marginal, which exists by
\(t\)-privacy. For each \(y\), complete this tuple to a sharing of
\(y\) from the corresponding conditional distribution, independently
given \(Y_A\). Independently of this family draw one sharing of \(x\).
Use it for every \(y\). This gives the required execution law at each
entry and simultaneous correctness. The reply on \(A\) stays fixed
as \(y\) varies. Its marginal is input independent. To form the whole
map \(p_j\) one needs only \(X_{B_j}\) and the independent family
\((Y_{B_j}(y))_y\). The former has the same law at every \(x\) by
privacy, which proves the assertion. The joint law of the functions
can depend on \(x\).
\end{proof}

\subsection{Counting decoder cells}

At \(x=\ones\), the joint image of \(F_z\) must be large enough
to distinguish all its members. At \(x=z\), every resulting
tuple must occupy a cell labeled \(z\) for the realized reply on
\(A\). The sum of the individual image sizes connects these two
requirements because its expectation uses only the separate
marginal laws.

For fixed \(a\) let \(N_z(a)\) count tuples from the remaining reply
alphabets that the decoder labels \(z\). Let \(b_i\) bound the number
of symbols at server \(i\). At \(x=z\), every projected image on
\(F_z\) has at most \(N_z(a)\) elements. At \(x=\ones\), the tuple of
functions is injective because \(a\) stays fixed. Thus, in the respective
experiments,
\[
    gN_z(a)\ \ge\ \sum_j |p_j(F_z)|,\qquad
    \prod_j |p_j(F_z)|\ \ge\ |F_z|.
\]
Write \(\E_x\) for expectation in the experiment with first input \(x\).
Transferring the terms of the sum separately by Lemma~\ref{lem:family}
and using the arithmetic--geometric mean inequality gives
\[
 \begin{aligned}
 g\E_{\ones}N_z(a)&=g\E_z N_z(a)\ge \sum_j\E_z|p_j(F_z)|\\
 &=\sum_j\E_{\ones}|p_j(F_z)|\ge \ceil{g|F_z|^{1/g}} .
 \end{aligned}
\]
The ceiling holds pointwise before averaging. The cells for distinct
outputs are disjoint at each fixed \(a\), so
\begin{equation}\label{eq:fibercount}
 \prod_{i\notin A} b_i
 \ \ge\ \frac1g\sum_{m=0}^\ell \binom{\ell}{m}
                    \ceil{g2^{m/g}}
 \ \ge\ (1+2^{1/g})^\ell .
\end{equation}
For example, two remaining servers at \((3,1)\) require at least
\(\frac12\sum_m \binom{\ell}{m}\ceil{2\sqrt{2^m}}\) cells.
For \(s\le2t\) the complement is itself private. One group then
forces exactly the lower bound \(\sum_z|F_z|=3^\ell\) on the
number of available cells.

Substituting \(b_i=2^{d_i}\), taking logarithms and averaging over all
\(t\)-sets \(A\) gives
\begin{equation}\label{eq:average}
 \frac{s-t}{s}\sum_i d_i\ \ge\ \ell\log_2(1+2^{1/g}).
\end{equation}
The logarithm is strictly greater than one for every finite \(g\).
This proves the two-client part of Theorem~\ref{thm:upper}.

\subsection{An entropy refinement}\label{sec:entropy}

The counting proof is complete. Its ceiling in~\eqref{eq:fibercount}
will be lost if we replace alphabet sizes by entropies, but the rate
bound~\eqref{eq:average} still holds with individual message entropies
in place of lengths. We use Shannon entropy in bits,
\(H(U)=-\sum_{u:\Pr[U=u]>0}\Pr[U=u]\log_2\Pr[U=u]\).
For a fixed function \(p\)
write \(h_z(p)=H(p(U_z))\) where \(U_z\) is uniform on \(F_z\).
At \(x=\ones\), injectivity and subadditivity imply
\(\sum_j h_z(p_j)\ge\log_2|F_z|\) for every realized family.
Lemma~\ref{lem:family} gives the same inequality in expectation at
\(x=z\).

Choose \(Z\) with law \(\Pr[Z=z]=|F_z|^{1/g}/K\), where
\(K=\sum_z |F_z|^{1/g}=(1+2^{1/g})^\ell\). Given \(Z=z\), run the
experiment at \(x=z\), then select \(y\) uniformly from \(F_z\),
independently of the sampled family. The output is \(Z\), and \(M_A\)
is independent of \(Z\). Upon conditioning further on the entire
family given \(Z\), only the index \(y\) is random. The entropy of
the joint reply outside \(A\) then dominates the average of the
group entropies. Writing \(A^c=[s]\setminus A\), we obtain
\begin{align*}
 \sum_{i\notin A} H(M_i)
 &\ge H(M_{A^c}\mid M_A)\\
 &=H(Z)+H(M_{A^c}\mid M_A,Z)\\
 &\ge H(Z)+\tfrac1g\E\log_2|F_Z|=\log_2 K .
\end{align*}
The equality on the second line uses decoding. The last equality
follows by substituting the law of \(Z\). Each individual entropy
is input independent, so the same averaging over \(A\) applies.

\section{One client and the sharing primitive}\label{sec:one}

\subsection{A polynomial mask and data in separate positions}

The one-client scheme packs binary outputs. The two-client scheme
will pack counts modulo three. Both use the same polynomial mask,
a form of the packing reviewed in~\cite[Section~2.2]{FIKW}.
Keeping the first \(t\) positions free of data will let the decoder
recover the mask directly. Let \(k=s-t\), let \(K=\Field_q\) with
\(q\ge s\), and choose distinct \(a_1,\ldots,a_s\in K\). For
\(c=(c_0,\ldots,c_{t-1})\in K^t\) write
\[
 P_c(T)=\sum_{j=0}^{t-1} c_j T^j,\qquad
 N(c)=(P_c(a_i))_{i=1}^s .
\]
To share \(v\in K^k\), choose \(c\) uniformly in \(K^t\) and send
the components of
\begin{equation}\label{eq:mds}
             W(v;c)=N(c)+(0^t,v).
\end{equation}

\begin{lemma}[MDS mask]\label{lem:mask}
The vectors \(N(c)\) form an \([s,t,s-t+1]\) maximum distance
separable (MDS) code. In~\eqref{eq:mds} every \(t\) shares are uniform
and independent of \(v\). All shares recover \(v\), and servers can
take linear combinations by operating on their own symbols.
\end{lemma}
\begin{proof}
A nonzero polynomial of degree below \(t\) has at most \(t-1\) roots.
A product of \(t-1\) distinct linear factors from the evaluation
points attains that many roots, including the empty product at \(t=1\).
The minimum distance follows. Evaluation on any \(t\) points is
injective by the same root bound and hence bijective between two sets of
size \(q^t\). Translating a uniform tuple preserves uniformity. The
first \(t\) shares determine \(P_c\), so subtraction at the remaining
points recovers \(v\). Explicitly, for the first \(t\) values \(w_i\)
the interpolant is
\[
 P_c(T)=\sum_{i=1}^t w_i
          \prod_{\substack{1\le j\le t\\ j\ne i}}
           \frac{T-a_j}{a_i-a_j}.
\]
Linearity follows directly from~\eqref{eq:mds}.
\end{proof}

For completeness, the field sizes used below exist for each prime
\(p\) and \(r\ge1\). In a splitting field of \(T^{p^r}-T\) over
\(\Field_p\) the derivative is \(-1\), so there are \(p^r\) distinct
roots. The map \(u\mapsto u^{p^r}\) preserves sums and products.
Its fixed points therefore form a field, closed also under inverses
of nonzero elements. This field has dimension \(r\) over \(\Field_p\).
We fix a public basis whenever coordinates are needed.

\subsection{Capacity with joint preprocessing}

FIKW~\cite[Lemma~3]{FIKW} give the ordinary download cut for a
surjective output. Here fixing one input to \(\ones\)
makes the AND surjective. We give the argument for fixed bit lengths.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:upper}]
For a single client, fix any \(t\) servers \(A\). Set \(x=\ones\)
and choose \(y\) uniformly in \(\V\). Privacy gives
\(H(y\mid M_A)=\ell\), and decoding gives
\(H(y\mid M_1,\ldots,M_s)=0\). Thus
\(\sum_{i\notin A}d_i\ge\ell\). Averaging yields
\(R\le(s-t)/s\).

For the reverse inequality choose \(K=\Field_{2^w}\) with \(2^w\ge s\).
Group \(wk\) AND results into \(k\) field symbols by the binary basis.
A joint encoder can share this vector by~\eqref{eq:mds} and have each
server return its symbol. It can also supply fresh, separate sharings
of the original inputs for input reconstruction. The replies have
exactly the sharing law of the output.
The download with zero padding is \(sw\ceil{\ell/(wk)}\), giving the
claimed limit. Together with~\eqref{eq:average} this proves the strict
separation.
\end{proof}

The same rate works even with independent preprocessing of the
\emph{pairs} \((x_i,y_i)\) before the gate is known. For a pair in
basis position \(h\) of slot \(j\), let \(b_h\) be the basis element
and \(e_j\) the slot vector. Independently share the four vectors
\[
             b_h e_j\,\ind_{\{(x_i,y_i)=u\}},
                   \qquad u\in\bits^2 ,
\]
with fresh masks. All shares together recover the pair. For a public
gate \(f_i\), the servers sum the contributions with \(f_i(u)=1\)
and add across the block. Add an independent sharing of zero per
block, supplied by one of its pair encoders, so even constant gates
have a uniform aggregate mask. Lemma~\ref{lem:mask} proves input
privacy by products, correctness by linearity and output privacy by
the uniform mask. This works for every choice of one truth table per
pair. Access to both arguments in each indicator is exactly the
extra power of the one-client encoder.

More generally, one joint holder of \(N\) bits can prepare all
multilinear monomials of degree at most \(d\) over \(\F\), including
the constant. For each monomial and each output position, share its
value times the basis and slot vector above, independently. Sum the
terms selected by the public polynomials and refresh with a zero
sharing. The same argument gives rate \(1-t/s\) for a list of
polynomials chosen after sharing, with polynomial upload and work
for fixed \(s,t,d\). Singletons permit input reconstruction for
\(d\ge1\). Appendix~\ref{app:pair} gives the exact finite binary
cost for three servers with privacy against one.

\section{Signed ternary sharing}\label{sec:signed}

The three possible numbers of zero inputs to an AND are \(0,1,2\).
A decoder only needs to know whether this count vanishes. We first
show how to hide the distinction between one and two in a single
pair of gates. Then we place many such tests in one field symbol.

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} gates in three trits}\label{sec:smallternary}

Take \((s,t)=(3,1)\). Index the two gates by \(j=0,1\).
Each of the four scalar encoders, holding bit \(b\) at gate \(j\),
chooses its own uniform trit \(u\) and distributes
\[
           (u,u,u)+(1-b)e_{j+2}\quad\text{over }\Field_3 ,
\]
where the three server positions start at one. The encoder of
\(x_j\) also gives all servers the same independent uniform
\(\sigma_j\in\Field_3^\times=\{1,2\}=\{1,-1\}\).
The signs are fresh across gates. No sign goes to the decoder.
Each server adds the two shares at a gate, multiplies the sum by
that gate's sign, then adds across gates. The three replies are
\begin{equation}\label{eq:trits}
 A=U,\qquad B=U+\sigma_0(2-x_0-y_0),\qquad
 C=U+\sigma_1(2-x_1-y_1),
\end{equation}
where \(U=\sum_j\sigma_j(u_{x_j}+u_{y_j})\). Thus the answer is
\((\ind_{\{A=B\}},\ind_{\{A=C\}})\) on every tape.

Conditional on the signs, a server sees four independent uniform
trits. Also \(U\) is uniform given the signs. A simulator draws
\(A\) uniformly and independently sets each difference from \(A\)
to zero for output one and to a uniform nonzero trit for output zero.
This gives the joint law in~\eqref{eq:trits}. For example, two zero
outputs give twelve equally likely triples, whereas two one outputs
give just the three constant triples.

\paragraph{Fixed bits.}
For \(m\) independent blocks, let \(w_m=\ceil{m\log_2 3}\), including
\(w_0=0\). Each server encodes its sequence of trits \(a_j\) as
\(P=\sum_{j=0}^{m-1}3^j a_j\) in \(w_m\) bits with leading zeros.
For \(\ell=2m+e\), \(e\in\{0,1\}\), a final unpaired AND uses the
one-bit replies of Section~\ref{sec:scalar} with fresh tapes. Each server
appends its extra bit \(a\) as the high bit, sending \(P+2^{w_m}a\).
The decoder strips this bit before dividing the low part repeatedly
by three. Invalid codes may be assigned any output. Hence
\[
 \begin{aligned}
 D_3(2m+e)&=3w_m+3e,\qquad D_3(6)=15,\\
 \lim_{\ell\to\infty}\frac{\ell}{D_3(\ell)}
    &=\frac{2}{3\log_2 3}\approx0.420620 .
 \end{aligned}
\]
In particular \(3^3=27\) fits in five bits per server. The six-gate
rate \(6/15=0.400000\) already exceeds \(0.376\).

Why does local XOR recoding fail for this equality test?
Every trit triple occurs on some input, by the simulator.
Suppose an injective encoding of the output were the XOR of three
locally recoded replies. Fix \(B=C=b\). Both choices \(A\ne b\) give the
same output, so their first recodings coincide. Varying \(b\) forces
all three first recodings to coincide, contradicting the output at
\(A=b\). Fixing the remaining digits gives the same contradiction after
packing. The binary construction in Section~\ref{sec:binary} retains
XOR after local unpacking.

\subsection{All server counts and thresholds}\label{sec:extension}

The field extension supplies enough distinct evaluation points for
the servers. Each gate still occupies one prime-field coordinate
and gets its own sign. In particular, the extension changes neither
the input alphabet nor the fixed binary download convention.
Choose \(r\ge1\) so that \(3^r\ge s\), put \(K=\Field_{3^r}\),
and fix a basis \(\beta_0,\ldots,\beta_{r-1}\) over \(\Field_3\).
There are \(k=s-t\) data slots. A block contains \(L=rk\) gates,
indexed by \(a=(j,h)\) with \(1\le j\le k\) and \(0\le h<r\).
Let \(u_a=\beta_h e_j\in K^k\).

\paragraph{Independent encoders.}
For each gate \(a\), the two encoders distribute the components of
\[
 X_{\cdot,a}=W((1-x_a)u_a;c_a^X),\qquad
 Y_{\cdot,a}=W((1-y_a)u_a;c_a^Y),
\]
where all coefficient vectors \(c_a^X,c_a^Y\) are independently
uniform in \(K^t\). The encoder of \(x_a\) also samples
an independent uniform sign \(\sigma_a\in\Field_3^\times\) and includes
it at every server. It never has to send it to the other encoder.
The slot and the choice of which input supplies the sign are public.
If a common encoder independent of roles is desired, every bit may
supply all slot versions on independent masks and a fresh sign.
Evaluation selects the required components. Unused components are
separately private and do not affect download.

\paragraph{Local evaluation and reconstruction.}
Server \(i\) computes \(M_i=\sum_a \sigma_a(X_{i,a}+Y_{i,a})\)
from its received field symbols and signs. By linearity the tuple
is \(M=W(v;c)\) with
\begin{equation}\label{eq:signed}
 \begin{aligned}
 c&=\sum_a \sigma_a(c_a^X+c_a^Y),\\
 v_j&=\sum_{h=0}^{r-1}
 \beta_h\,\sigma_{j,h}(2-x_{j,h}-y_{j,h}).
 \end{aligned}
\end{equation}
Interpolate using Lemma~\ref{lem:mask} and expand each recovered
\(v_j\) in the public basis. Each coefficient is a prime-field
element. It vanishes precisely when both input bits equal one.
This holds simultaneously on all coordinates for every tape.
Applying the same interpolation separately to the uploaded shares
recovers each input bit.

\paragraph{Coalition views and transcript privacy.}
Fix a coalition of at most \(t\) servers and condition on all signs.
For each bit, the shares observed by this coalition are uniform by
Lemma~\ref{lem:mask}, and they are independent across bits. The signs
themselves are input independent. This proves privacy of the entire
server view, including its deterministic replies.

Conditional on all signs, \(c\) in~\eqref{eq:signed} is uniform in
\(K^t\), since any one summand contains an independent uniform vector
multiplied by a nonzero scalar. Hence \(c\) is independent of the signs.
For every zero output bit the corresponding nonzero count times its
own sign is uniform on \(\{1,2\}\). For a one output bit it is zero.
Sample these prime-field coefficients independently, assemble the
\(v_j\), draw \(c\) independently and output \(W(v;c)\).
This exactly simulates the replies. One sign shared across several
coordinates could preserve ratios of nonzero counts. Independent
signs prevent this leakage. They are applied to separate scalar
contributions before addition, so the extension degree increases the
number of tests without mixing the tests at the decoder.

\paragraph{Download and randomness.}
One field mask coefficient uses \(r\) uniform trits. A sign uses a
fair bit. This is finite private randomness, with no common tape
between clients. Exact uniform trits cannot be generated by a bounded
number of fair bits, since their probabilities are not dyadic.
For \(m\) blocks each server packs its \(rm\) trits in
\(\ceil{rm\log_2 3}\) bits. The total is
\[
       s\ceil{rm\log_2 3},\qquad
       \lim_{m\to\infty}
       \frac{mr(s-t)}{s\ceil{rm\log_2 3}}
            =\frac{1-t/s}{\log_2 3}.
\]
For any length take \(m=\ceil{\ell/L}\) and fill unused positions
with public inputs using fresh independent tapes. Their outputs are
public, so the simulation remains valid. This proves achievability.
When \(s\le2t\), \(g=1\) in Theorem~\ref{thm:upper}, proving
\eqref{eq:exact} even with both additional privacy and scalar sharing.

\begin{corollary}[AND of \(d\) inputs]\label{cor:dary}
For \(d\ge2\), let \(p\ge d+1\) be prime and \(p^r\ge s\).
Independent scalar sharing over \(\Field_{p^r}\) achieves limiting
rate \((1-t/s)/\log_2 p\) for coordinatewise \(d\)-ary AND with
the same correctness and privacy guarantees.
\end{corollary}
\begin{proof}
Share each complement separately in its assigned basis position.
One designated encoder per gate provides an independent uniform
multiplier from \(\Field_p^\times\). Multiply the local sum of all
\(d\) shares by this multiplier. The unscaled count of zero inputs
is in \(\{0,\ldots,d\}\) and vanishes modulo \(p\) exactly for the
all-ones input. A nonzero count times a uniform multiplier is uniform
on \(\Field_p^\times\). The same interpolation, product law of views
and transcript simulation now apply over \(\Field_p\). Packing \(rm\)
base-\(p\) digits at each server costs \(\ceil{rm\log_2 p}\) bits.
\end{proof}

\subsection{Where linear reconstruction fails}\label{sec:linear}

Reverse sampling~\cite[Section~4.1, Proposition~9]{BGILT} makes the
contributions of two private groups cancel in a four-corner sum.
For attainment we use replicated CNF sharing~\cite[Section~2.2]{FIKW}.

\begin{samepage}
Throughout this subsection the two clients use independent private
tapes, with zero error and perfect \(t\)-privacy as in Section~1.1.\nopagebreak[4]
\begin{proposition}\label{prop:cuts}
Suppose that after an invertible relabeling \(P\) of the output,
reconstruction is binary affine in the fixed reply bits. If \(s\le2t\)
no positive length is possible. If \(s>2t\) the rate is at most
\(1-2t/s\). The latter bound is attained at \(s=2t+1\).
\end{proposition}
\end{samepage}
\begin{proof}
Take disjoint sets \(A,B\) of size at most \(t\), with union of size
\(\min(s,2t)\), and put \(J=[s]\setminus(A\cup B)\).
Hold \(Y_A\) fixed across all \(y\) and independently hold \(X_B\)
fixed across all \(x\), completing each sharing conditionally as in
Lemma~\ref{lem:family}. Every cell has the correct law. In a realized
table, replies on \(A\) depend only on \(x\), and those on \(B\)
only on \(y\). Write
\[
        P(x\AND y)=w\oplus\bigoplus_{i=1}^s L_i M_i(x,y)
\]
with binary linear maps \(L_i\). XOR the equations at
\((x,y),(x,0),(0,y),(0,0)\). The constant and all terms on
\(A\cup B\) cancel. Thus \(P(x\AND y)\oplus P(0)\) lies in the
sum of the images for \(i\in J\). Taking \(x=\ones\) gives all
of \(\V\), so \(\sum_{i\in J}d_i\ge\ell\). For empty \(J\) this is
impossible. Otherwise averaging over all such \(J\) proves the bound.
The cancellation for empty \(J\) also works with alternating sums
over any field.

For attainability with \(2t+1\) servers, share each bit \(b\) as
uniform binary pieces \(b_I\) indexed by the \(t\)-subsets \(I\)
of \([s]\), subject to \(\bigoplus_I b_I=b\). Give each piece to
all servers outside its index. Each private coalition misses a piece
and so sees a uniform proper subcollection. Expand \(xy\) for one
gate into the XOR of \(x_I y_J\) over ordered pairs. Assign each
term to the first server outside \(I\cup J\), which exists since
\(|I\cup J|\le2t\). Each server sends the XOR of its assigned terms.
This is linear sharing with linear reconstruction at rate \(1/(2t+1)\).
An input encoder can independently supply a uniformly random tuple
of pads subject to zero total XOR across servers. Adding them gives uniform
replies conditional on their XOR.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:exact}]
Section~\ref{sec:extension} gives the rate and exact capacity claims.
Proposition~\ref{prop:cuts} identifies the linear-impossible range.
At \(s=2t+1\) the signed construction gives
\[
 \frac{t+1}{(2t+1)\log_2 3}>\frac1{2\log_2 3}
                 \approx0.315465 ,
\]
whereas \(1/(2t+1)\to0\). Dividing the former rate by the latter
gives the asserted factor.
\end{proof}

\section{Bounded fair coins and XOR after unpacking}\label{sec:binary}

We now require that all encoders consume a bounded number of fair
bits. A reply with three possible values can still arise from binary
coins if its probabilities are unequal. We give two ways to do this.
The first works independently on every input bit. The second reduces
the number of coins by allowing joint preprocessing of two coordinates
of one client's vector.

\begin{theorem}[Fair-coin download]\label{thm:main}
For \(s=3,t=1\) both methods have zero error, perfect privacy,
output-only transcript privacy and download
\begin{equation}\label{eq:download}
 \Dl(2m+e)=4m+\ceil{m\log_2 3}+3e,\qquad e\in\{0,1\}.
\end{equation}
Six ANDs use \(5+6+6=17\) bits, giving \(6/17\approx0.352941\).
The limiting rate is \(2/(4+\log_2 3)\approx0.358104>1/3\).
Neither method uses ternary randomness. More generally, for
\(s=2t+1\) independent scalar encoders attain limiting rate
\(2/(4t+\log_2 3)>1/(2t+1)\).
\end{theorem}

\subsection{One sharing rule for each input bit}\label{sec:scalar}

Work over \(\F\) with addition denoted by \(+\).
On two gates put \(w=(x_0,y_0,x_1,y_1)\) and define
\[
 H(v)=(v_0v_1,v_2v_3),\qquad
 \beta(v,v')=H(v+v')+H(v)+H(v').
\]
Thus \(\beta\) consists of the two cross terms of each product.
Each scalar encoder draws four independent fair bits
\(p_i,q_i,m_i,u_i\) and sets \(r_i=w_i+p_i+q_i\). It distributes
\[
\begin{array}{@{}cl@{}}
\toprule
\text{Server}&\text{Share of scalar } w_i\\
\midrule
1&(p_i,q_i)\\
2&(p_i,r_i,m_i,u_i)\\
3&(q_i,r_i,m_i+p_iq_i,u_i)\\
\bottomrule
\end{array}
\]
The rule uses no knowledge of another input. The first view is
uniform. For fixed \(w_i\) the second view determines \(q_i\) from
\(p_i,r_i\). The third determines \(p_i\) from \(q_i,r_i\) and then
recovers \(m_i\) by undoing its shift. Both maps from the four coins
are bijective, giving uniform views. Independence across bits proves
privacy of the complete server views. Adding the three pieces
\(p_i,q_i,r_i\) recovers the input.

The usual three-piece expansion would give server 1 the two bits
\(\beta(p,q)\). To save download we want its reply to omit one
of the four words. Any change to this term must be recoverable by
the other two servers from their own shares. Server 1 computes
\[
 a=p_0+p_1+q_2,\qquad b=q_0+q_1+p_2,\qquad
 A=(a\lor b,\ p_3a+q_3b).
\]
When the first coordinate vanishes so does the second. To cancel
the change from the usual \(\beta(p,q)\), put
\begin{align*}
 K(v)&=(v_0+v_1+v_2+(v_0+v_1)v_2,\ (v_0+v_1)v_3),\\
 L(v)&=(v_0+v_1+v_2,0),\qquad U(v)=(v_0+v_1,v_2+v_3).
\end{align*}
With \(pq\) denoting coordinatewise multiplication, we claim
\begin{equation}\label{eq:scalaridentity}
 A=\beta(p,q)+K(p)+K(q)+L(pq).
\end{equation}
Indeed, \(a\lor b=a+b+ab\). The mixed terms of \(ab\) are
\(p_0q_1+p_1q_0+p_0q_0+p_1q_1+p_2q_2\). Its other terms are
\((p_0+p_1)p_2+(q_0+q_1)q_2\). The second coordinate has mixed
terms \(p_3q_2+q_3p_2\) and the two remaining terms are the second
coordinates of \(K(p),K(q)\). The key point is that every extra
mixed product \(p_iq_i\) in \(L(pq)\) belongs to one scalar encoder.
That encoder already supplied a sharing of the product as \(m_i\)
and \(m_i+p_iq_i\). The two helpers can therefore cancel the
corrections locally.

Writing \(m\) for the vector of mask bits \(m_i\), the helpers return
\begin{align*}
 B&=\beta(p,r)+H(p)+H(r)+K(p)+L(m)+U(u),\\
 C&=\beta(q,r)+H(q)+K(q)+L(m+pq)+U(u).
\end{align*}
Server 3 uses the shifted vector as received. Equation~\eqref{eq:scalaridentity}
and linearity of \(L\) give
\[
 A+B+C=H(p)+H(q)+H(r)+\beta(p,q)+\beta(p,r)+\beta(q,r)
       =H(w).
\]
The selectors \(a,b\) are independent fair bits, independent also
of \(p_3,q_3\). Hence \(A\) has probabilities \(1/4,3/8,3/8\) on
\((0,0),(1,0),(1,1)\), respectively. Conditional on the other masks
the pad \(U(u)\) makes \(B\) uniform. A simulator draws \(A\) from
this law and \(B\) independently uniformly, then sets \(C=H(w)+A+B\).

\paragraph{Packing and the final gate.}
For a single gate use the same scalar shares. Put \(h(v)=v_0v_1\)
and \(b(v,v')=v_0v'_1+v_1v'_0\). The one-bit replies are
\[
 b(p,q),\qquad b(p,r)+h(p)+h(r)+u_0,\qquad
 b(q,r)+h(q)+u_0 .
\]
Their sum is \(h(p+q+r)\). The first reply has an input-independent
law, the second is independently uniform, and the third is determined
by the output and the first two. This is the leftover gate used also
in Section~\ref{sec:smallternary}.

With the first coordinate as the low bit, the three possible first
words on a pair are \(0,1,3\). Encode these, in order, as ternary
digits \(0,1,2\). For \(m\) two-gate blocks the first server packs
these digits into \(w_m\) bits. The helpers each concatenate \(2m\)
bits. An optional final bit on each server is appended at the binary
high end as in Section~\ref{sec:smallternary}. After unpacking,
replace digits by their original words and XOR the three strings.
Independence of the blocks and deterministic packing preserve the
privacy statements. This gives~\eqref{eq:download}. For example,
the first codes \(0,1,2,3\) for six gates unpack to \(0,1,3,4\).
Their nonzero XOR
shows why the unpacking need not be affine. All four occur with
the two helpers zero by choosing the appropriate output.

\subsection{Independent scalar sharing at higher thresholds}\label{sec:helpers}

For \(s=2t+1\), designate one server to send the three-symbol
reply. Let \(J\) be the set of the other \(2t\) servers, the
helpers. Begin with the replicated sharing of
Proposition~\ref{prop:cuts} (see also~\cite[Section~2.2]{FIKW}).
Write \(v_{I,i}\) for the piece of bit \(w_i\) indexed by the
\(t\)-set \(I\), and \(v_I\) for the
four pieces of a two-gate block at that index. The special server
knows the pieces for \(I\subseteq J\). Place such sets containing
the first helper in \(\mathcal P\) and the others in \(\mathcal Q\).
Each complementary pair within \(J\) is split between the classes.
Define
\[
       p_i=\sum_{I\in\mathcal P}v_{I,i},\qquad
       q_i=\sum_{I\in\mathcal Q}v_{I,i}.
\]
These are independent fair bits because the sets are nonempty and
the pieces visible to the special server are a proper subcollection.
The same scalar encoder sends the helpers an additive sharing of
\(p_iq_i\), using \(2t-1\) fresh bits and setting the last share to
enforce the sum. The special server gets none. Any \(t\) servers see
only a proper subcollection of these shares, uniform even conditional
on all the original pieces. Thus the augmented shares remain private.

The special server returns \(A\) as in~\eqref{eq:scalaridentity}.
To distribute the other terms write \(D(v,v')=(v_0v'_1,v_2v'_3)\).
Expand \(H(w)=\sum_{I,I'} D(v_I,v_{I'})\). Ordered pairs crossing
between \(\mathcal P\) and \(\mathcal Q\) in either direction sum
to \(\beta(p,q)\). For every remaining ordered pair some helper is
outside \(I\cup I'\). Otherwise the union covers all \(2t\) helpers,
forcing complementary subsets of \(J\), already removed. Assign
each remaining term to the first helper outside the union. The same
rule assigns the quadratic terms of \(K(p)\) and \(K(q)\) since
their two indices lie in the same class. Linear terms need only a
helper outside one index. Each helper also adds its shares of the
three products in \(L(pq)\) to its first bit. The helpers' total is
then \(H(w)+A\).

Independently draw a uniform tuple of two-bit pads subject to zero
sum across the helpers and add each pad to its helper's reply.
A single scalar encoder in the block can supply this tuple using
fresh fair bits. This leaves the server views private, and
given \(A\) the helper replies are uniform subject only to their
required sum. The special reply has the earlier input-independent
law. On an unpaired gate use the construction of
Proposition~\ref{prop:cuts} with zero-sum pads across all servers.
This proves output-only privacy as well.
With the same packing the download is
\[
 4tm+\ceil{m\log_2 3}+(2t+1)e,\qquad
 D(6)=12t+5 .
\]
The limiting rate is \(2/(4t+\log_2 3)>1/(2t+1)\) since \(3<4\).
The number of uploaded pieces may grow exponentially with \(t\).

\subsection{A vector encoder using fewer coins}\label{sec:block}

The paired-vector construction below spends five fair coins
per client on two gates. The independent scalar encoders above
spend eight. The saving comes from allowing the two coordinates
of each client's sharing to depend on one another.

Here write \(uv\) for the componentwise product
\(u\AND v\) and \(\oplus\) for binary vector addition. Identify a word
\((u_0,u_1)\) with the integer \(u_0+2u_1\) when displaying or packing
it. All products of words before packing are componentwise.

\paragraph{Making one coordinate vanish.}
Start with the product \(ac\) of two independent two-bit masks. We
want its low bit to vanish when \(c_0=a_1\), and its high bit to vanish
when \(c_0\ne a_1\). Replacing the factor \(c_0\) in \(a_0c_0\) by
\(c_0\oplus a_1\) costs the first client just \(a_0a_1\). The analogous
change to \(a_1c_1\) costs the second client \(c_1(1\oplus c_0)\).
Thus set
\[
 F(a)=(a_0a_1,0),\qquad G(c)=(0,c_1(1\oplus c_0)).
\]
Here \(t\) temporarily denotes the selector \(c_0\oplus a_1\).
The corrected product is
\begin{equation}\label{eq:trit}
 T(a,c)=ac\oplus F(a)\oplus G(c)
       =\bigl(a_0t,\ c_1(1\oplus t)\bigr).
\end{equation}
The two coordinates cannot both equal one. Thus the first reply
uses the words \(0,1,2\), already in ternary digit order. Each
occurs, as the table shows.
\[
\begin{array}{c@{\quad}rrrr}
\toprule
 a\backslash c&0&1&2&3\\
\midrule
 0&0&0&2&0\\
 1&0&1&2&1\\
 2&0&0&0&2\\
 3&1&0&1&2\\
\bottomrule
\end{array}
\]
Each correction depends on one mask alone. This is what lets the two
clients arrange its cancellation at the other servers.

The first client draws independent uniform words \(a,u\in V_2\) and
a uniform \(h\in\{0,1\}\), supported on the low bit. The second draws
independent uniform \(c,v\in V_2\) and a uniform \(k\in\{0,2\}\),
supported on the high bit. Put \(b=x\oplus a\) and \(d=y\oplus c\).
The clients distribute the following shares.
\[
\begin{array}{c@{\qquad}ll}
\toprule
 i & X_i & Y_i\\
\midrule
 1 & a & c\\
 2 & (b,u,h) & (d,v,k)\\
 3 & (b,u\oplus a,h\oplus F(a)) &
     (d,v\oplus c,k\oplus G(c))\\
\bottomrule
\end{array}
\]
Together the shares recover each vector by adding its mask to
its masked value. Server 1 receives independent uniform words.
For fixed \(x\), the map
from \((a,u,h)\) to \(X_2\) is a bijection. The map to \(X_3\) is also
a bijection onto the same set. Given \(b\) and \(x\), recover \(a\),
then undo the two shifts, using that \(F(a)\) is supported on the low
bit. The same argument uses the high bit for \(G(c)\). Independence
of the two clients now gives the required joint law at each server.

In server order, the three unpacked replies are
\begin{align*}
 A &= T(a,c),\\
 B &= bd\oplus ud\oplus vb\oplus h\oplus k,\\
 C &= (u\oplus a)d\oplus(v\oplus c)b
           \oplus(h\oplus F(a))\oplus(k\oplus G(c)).
\end{align*}
Server 3 uses the parenthesized quantities as received. Adding the
last two replies cancels \(ud,vb,h,k\) and leaves
\(bd\oplus ad\oplus cb\oplus F(a)\oplus G(c)\). Hence
\begin{equation}\label{eq:correct}
 A\oplus B\oplus C
 = ac\oplus bd\oplus ad\oplus cb
 = (a\oplus b)(c\oplus d)=xy
\end{equation}
for every choice of the masks.

\paragraph{What the decoder sees.}
For any fixed inputs, \(A\) has probabilities \(1/2,1/4,1/4\) on
\(0,1,2\). Conditional on \(a,c,u,v\), the sum \(h\oplus k\) is
uniform on \(V_2\). Thus \(B\) is uniform and independent of \(A\).
Given just the output \(z\), one can sample \(A,B\) by these rules
and set \(C=z\oplus A\oplus B\). This reproduces the full reply law.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Run the two-coordinate construction on \(m\) disjoint blocks with
independent tapes. Server 1 writes the integer
\[
             A_*=\sum_{j=0}^{m-1}3^j A_j
\]
in \(\ceil{m\log_2 3}\) bits with leading zeros. Servers 2 and 3
concatenate their respective two-bit words in the same block order.
The decoder recovers the \(A_j\) by successive divisions by three,
represents each digit as a two-bit word, and uses~\eqref{eq:correct}.
The low \(w_m\) bits must represent a number below \(3^m\).

If \(e=1\), use the same formulas in dimension one with
\(F=G=h=k=0\) and fresh independent bits \(a,u,c,v\). Each server
appends its reply as one high bit. In particular, server 1
sends \(A_*+2^{w_m}A_{\mathrm{last}}\). For \(m=1\), a zero digit
and final bit one give code \(4\), leaving code \(3\) unused.
The decoder removes the high bit before processing the digits.
Privacy and~\eqref{eq:correct} still hold. To check
the joint reply law, observe that \(A=ac\) is one with probability
\(1/4\). On the event \(b=d=0\), of probability \(1/4\), one has
\(A=xy\) and \(B=0\). For every other pair \(b,d\), at least one of
\(u,v\) enters \(B\) with coefficient one, so \(B\) is conditionally
uniform. Thus the law of \((A,B)\), and hence of \((A,B,C)\), is
determined by \(xy\).

Independence across blocks preserves both privacy properties. Packing
is deterministic, so it preserves them too. The lengths are
\((\ceil{m\log_2 3}+e,2m+e,2m+e)\), giving~\eqref{eq:download}.
At \(m=3,e=0\) the first length is five since \(16<27\le32\).
Dividing~\eqref{eq:download} by \(\ell\) and taking reciprocals gives
the limit. Its strict advantage follows from \(3<4\).
\end{proof}

The protocol uses \(5m+2e\) random bits and \(12m+5e\) upload bits
per client. The upload count uses one bit for each low- or high-bit
share of a correction. Ordinary radix conversion takes \(O(\ell^2)\)
bit operations by repeated multiplication or division by three.
The remaining operations take linear time.

\paragraph{Where nonlinearity matters.}
For six ANDs, hold both six-bit helper replies at zero. The codes
\(0,1,2,3\) of server 1 unpack to the integers \(0,1,2,4\),
respectively, with the first block in the low bits. All four triples
are attainable. Take \(x=\ones\), set \(y\) to the unpacked word, and
use the positive probability of the prescribed digits and \(B=0\) on
every block. The four input strings have XOR zero, while their outputs
have nonzero XOR. No affine map agrees with the decoder even on the
supported triples.

\section{Finite bounds for three servers}\label{sec:lower}

In the rest of the main text take \(s=3,t=1\). A \emph{group decoder}
maps each reply separately into a group, takes the ordered product,
then applies an arbitrary function to the product. Local maps may be
nonlinear and many-to-one.

\begin{theorem}[Small downloads]\label{thm:finite}
With two independent vector encoders, the minimum download for one
AND is three bits and for two ANDs is six bits, allowing arbitrary
decoders. For three ANDs the minimum is nine bits among group decoders
over groups of order eight. With arbitrary decoding, the only eight-bit
splits left by our bounds, up to server order, are \((3,3,2)\) and
\((4,2,2)\).
\end{theorem}

The ordinary cut first limits the lengths of the two shorter
replies. A projection bound then counts how many pairs of symbols
those replies must offer. For two ANDs on five bits, only
\((2,2,1)\) survives both tests. We exclude it by studying the
support of reply tables, without limiting the sizes of the shares.
For three ANDs the nine-bit minimum is over the union of the five
group classes and is attained by XOR. The unrestricted case remains
open.

\subsection{Fixing shares across many inputs}

Applying reverse sampling~\cite[Section~4.1]{BGILT} on both input
axes gives a table. As in Lemma~\ref{lem:family}, privacy controls
the law of a whole function. Here we will use the law of each
entire row and, separately, of each entire column.

\begin{lemma}[Coupled tables]\label{lem:table}
Name the servers \(A,B,C\) in any order. One can couple executions at
all pairs \(x,y\in\V\) so that the replies have the form
\[
              a(x),\qquad b(y),\qquad c(x,y).
\]
Every entry has the original execution law at its input pair, and
\(D(a(x),b(y),c(x,y))=x\AND y\) simultaneously at all entries.
The laws of \(a(x)\) are identical over \(x\), and those of \(b(y)\)
are identical over \(y\). The entire row \((c(x,y))_{y\in\V}\) has
the same distribution for each \(x\). The analogous assertion holds
for columns.
\end{lemma}

\begin{proof}
Sample \(X_B\) from its common marginal law. For each \(x\), complete
it to a sharing of \(x\) using the conditional law given \(X_B\).
Independently, sample \(Y_A\) once and complete it for each \(y\) in
the same way. Use all pairs of these completions. Server \(A\) sees
\((X_A(x),Y_A)\) and server \(B\) sees \((X_B,Y_B(y))\). Independence
of the two families gives the correct law at every entry. There are
finitely many entries, so correctness holds simultaneously with
probability one.

The marginal assertions for \(a,b\) follow from privacy. A row of
\(c\) is computed from \(X_C(x)\) and the independent family
\((Y_C(y))_y\). The law of \(X_C(x)\) is independent of \(x\), which
proves the row assertion. Interchanging clients proves the column
assertion.
\end{proof}

In particular, the proof of Proposition~\ref{prop:cuts} with
\(J=\{i\}\) forces every \(d_i\ge\ell\) for binary affine decoding
even after permuting output labels.

\subsection{The entropy bound and its limits}

We specialize the surjective-output cut of FIKW~\cite[Lemma~3]{FIKW}
to three servers. Take \(x=\ones\), let \(y\) be uniform, and put
\(Z=x\AND y\).
For any ordering \(i,j,k\), privacy and correctness give
\begin{equation}\label{eq:cut}
 \ell=H(Z\mid M_i)\le H(M_j,M_k\mid M_i)
                  \le H(M_j)+H(M_k)\le d_j+d_k .
\end{equation}
Indeed, \(M_j,M_k\) determine \(Z\) once \(M_i\) is known. The same
reasoning gives \(H(M_j,M_k\mid S_i)\ge\ell\), since \(S_i\)
determines \(M_i\).

One cannot assign this conditional lower bound to a single reply.
In the six-coordinate vector scheme of Section~\ref{sec:block},
each first digit has entropy
\(3/2\) and each helper word is uniform. The single-reply laws are
input-independent, so for every input distribution,
\[
 H(M_1\mid S_2)\le H(M_1)=9/2<6,\qquad
 \sum_{i=1}^3 H(M_i)=9/2+6+6=33/2<18 .
\]
In particular, the inequality \(\sum_i H(M_i)\ge 3\ell\) fails even
with perfect privacy and zero error. How much more can the Shannon
inequalities alone give? In the next proof \(t\) denotes the weight
of a rank function, with the privacy threshold fixed at one.

\begin{proposition}[Four-variable Shannon relaxation]\label{prop:lp}
Consider the normalized, monotone, submodular set functions on
\(\{Z,M_1,M_2,M_3\}\), written in entropy notation, subject to
\[
 H(Z)=\ell,\quad H(Z,M_i)=\ell+H(M_i),\quad
 H(Z,M_1,M_2,M_3)=H(M_1,M_2,M_3).
\]
The minimum of \(\sum_i H(M_i)\) is \(3\ell/2\).
With additional nonnegative caps \(H(M_i)\le d_i\), feasibility is
equivalent to the three pair inequalities \(d_j+d_k\ge\ell\).
\end{proposition}

\begin{proof}
Summing~\eqref{eq:cut} gives the lower bound. For equality use the
binary linear rank function of three independent symbols \(U,V,W\)
as replies and \((U\oplus V,U\oplus W)\) as output, multiplied by
\(\ell/2\). In this rank function any one reply is independent of the
output.

For caps \(a\le b\le c\), give that same rank function weight
\(t=\min(a,\ell/2)\). Add with weight \(\ell-2t\) the rank function
in which the smallest reply is constant, the other two are independent
bits and their XOR is the output. The resulting output rank is
\(\ell\), and the reply ranks \(t,\ell-t,\ell-t\) fit because
\(a+b\ge\ell\) and \(b\ge\ell/2\). Nonnegative combinations preserve
the required inequalities.
\end{proof}

These rank functions establish feasibility of the relaxation only.
They do not supply two separate encoders for AND.

\subsection{Counting outputs with a fixed first reply}

The cut uses only the number of possible outputs. The coupling
also controls the sizes of the fibers of a reply map. Fix the
first reply as \(y\) varies. At \(x=\ones\), a collision in the
second reply forces distinct symbols in the third. At \(x=z\),
each fiber of the second reply meeting \(F_z\) needs a separate
cell labeled \(z\). Counting these fibers retains the integer
restrictions on the two alphabets.

\begin{lemma}[Projection bound]\label{lem:projection}
If the reply alphabets of servers \(B,C\) have sizes at most \(b,c\),
respectively, then
\begin{equation}\label{eq:projection}
 bc\ \ge\ \min_{\pi}\ \sum_{U\in\pi}|\downarrow U|,\qquad
 \downarrow U=\{z\in\V: F_z\cap U\ne\varnothing\},
\end{equation}
where \(\pi\) ranges over partitions of \(\V\) into at most \(b\)
classes, each of size at most \(c\).
\end{lemma}

\begin{proof}
Hold \(Y_A\) fixed across all \(y\) as in Lemma~\ref{lem:table}.
For a given \(x\), independently draw one full sharing of \(x\).
The replies become a constant \(\alpha\) and two maps \(p(y),q(y)\).
The law of \(\alpha\) and the law of the whole map \(p\) are separately
independent of \(x\). For \(p\) this follows because it uses only
\(X_B\) and the independent family \((Y_B(y))_y\).

At \(x=\ones\), correctness makes \(y\mapsto(p(y),q(y))\) injective,
so every fiber of \(p\) has size at most \(c\). This property transfers
to every \(x\) by the common law of \(p\). Let \(N_z(\alpha)\) count
pairs \((v,w)\) for which \(D(\alpha,v,w)=z\). At \(x=z\) we have
\(N_z(\alpha)\ge |p(F_z)|\). Taking expectations for each \(z\) at
that input and using the two common marginal laws gives
\[
 bc\ \ge\ \sum_z \E N_z(\alpha)
     \ \ge\ \E\sum_z |p(F_z)|
     \ =\ \E\sum_{U\in\pi(p)}|\downarrow U|,
\]
where \(\pi(p)\) is the fiber partition. This proves the bound without
assuming a common joint law for \((\alpha,p)\).
\end{proof}

The cases \(c=1,2\) suffice for every exclusion we need from this
lemma. A singleton \(y\) contributes \(2^{|y|}\), where \(|y|\) is
its Hamming weight, and these contributions sum to \(3^\ell\).
For distinct \(u,v\), put \(L_y=\downarrow\{y\}\). If one word is
coordinatewise below the other, the smaller set has at most half
the size of the larger. Otherwise the intersection has at most half
the size of each set. In either case
\[
 |L_u\cup L_v|\ \ge\ \tfrac23\bigl(|L_u|+|L_v|\bigr).
\]
For \(c=2\) this gives \(2\cdot3^{\ell-1}\), attained by pairing
words that differ in one fixed coordinate whenever \(b\ge2^{\ell-1}\).

\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
\(\ell\) & Excluded splits & \((b,c)\), in order & Required cells\\
\midrule
1 & \((1,1,0)\) & \((2,1)\) & \(3\)\\
2 & \((3,2,0)\) & \((4,1)\) & \(9\)\\
2 & \((3,1,1)\) & \((2,2)\) & \(6\)\\
3 & \((4,4,0), (5,3,0)\) & \((16,1),(8,1)\) & \(27\)\\
3 & \((4,3,1), (5,2,1)\) & \((8,2),(4,2)\) & \(18\)\\
\bottomrule
\end{tabular}
\end{center}

A shorter download can be padded to the budget under test. Sort the
three lengths in decreasing order, impose~\eqref{eq:cut}, and take
\(b,c\) to be the alphabet caps of the two shorter replies. In every
row of the table \(bc\) falls below the required number of cells.
At budgets \(2,5,8\), respectively, this leaves no split for one AND,
only \((2,2,1)\) for two ANDs, and \((3,3,2),(4,2,2)\) for three ANDs.
The latter two pass~\eqref{eq:projection} in every server order.
Indeed, \(b,c\ge4\), and partitioning by one coordinate gives two
classes of size four whose down-sets have sizes four and eight.

\section{Five bits cannot compute two ANDs}\label{sec:five}

The split \((2,2,1)\) leaves room for two output labels at each pair
of long replies. The main difficulty is that the binary reply must
distinguish those labels \emph{consistently} across all realizations of
the coupled table. We describe the finite reduction and the exhaustive
test. No enumeration of input shares or of their probabilities is needed.

\subsection{Necessary conditions on a support}

Identify \(V_2\) with \(V=\{0,1,2,3\}\) as in Section~\ref{sec:block}.
We can assume each two-bit reply uses all four symbols. If a symbol is
unused, split a used symbol into copies by an independent local coin,
and let the decoder identify the copies. This changes neither the
lengths nor correctness. By privacy every symbol then has positive
probability at every input.

Apply Lemma~\ref{lem:table} with \(A,B\) the four-valued servers. A
realization gives maps \(a,b:V\to V\) and a binary table \(c\). Define
\[
 L(a,b)=\{(a(x),b(y),x\AND y):x,y\in V\},\qquad
 U=\bigcup_{(a,b)\in\mathcal R}L(a,b),
\]
where \(\mathcal R\) is the support of the random pair \((a,b)\).
A \emph{cell} \((i,j)\) is a pair of long replies. Each triple
\((i,j,z)\in U\) requires output label \(z\) at that cell. A cell
can have at most two labels because \(c\) is binary. Call a cell
with two labels \emph{double}. Its two labels force opposite bits,
with the assignment fixed by the decoder.

At \(y=3\) the four outputs are all distinct. Thus a fiber of \(a\)
has size at most two, since \(b(3)\) is fixed within the table.
Likewise \(x=3\) bounds the fibers of \(b\). There are 204 maps
satisfying this fiber bound. Of the ordered pairs of these maps,
\(27{,}360\) pass the two-label condition on their own \(L(a,b)\).
We call these pairs candidates. For each \(x,s\in V\) the event
\(a(x)=s\) must have a witness in \(\mathcal R\), and likewise for
\(b(y)=s\). These are 32 required events.

\subsection{Enumerating unions of labels}

The search maintains a partial union \(u\subseteq U\) and an upper bound
\(R\supseteq\mathcal R\) on the support. Write \(L(p)=L(a,b)\) for a
candidate \(p=(a,b)\). A candidate is \emph{compatible} with \(u\)
if \(u\cup L(p)\) has at most two labels per cell. The following
reductions preserve at least one branch for every possible protocol.

\paragraph{Symmetries.}
We can rename the two long reply alphabets separately, exchange the
two bit coordinates of both inputs and the output, or transpose the
table while exchanging the clients and servers \(A,B\). Rename each
map's symbols in order of first occurrence, starting at zero. Let
\(\kappa(p)\) be the pair consisting of \(-|L(p)|\) and the least
normalized map pair under the coordinate exchange and transposition,
using lexicographic order. There are 20 distinct keys. Guess the least
key in the true support. A single global symmetry sends a witness
for that key to its normalized representative. Start \(u\) with the
representative's labels and retain all compatible candidates with
key at least the guessed key. Only the chosen witness is normalized
inside a branch. Other candidates keep their original symbol names.

\paragraph{Covering the required events.}
For a fixed starting case, recompute \(R\) as all retained candidates
compatible with \(u\). Reject if any required event lacks a witness
in \(R\). If some event has no witness with \(L(p)\subseteq u\),
choose such an event with the fewest compatible witnesses. Recurse
on \(u\cup L(p)\) for each of them. Every genuine support includes
a witness for the chosen event, so some branch still has
\(u\subseteq U\). Each step adds a label.

\paragraph{Deciding the remaining labels.}
Once all events have witnesses inside \(u\), keep \(R\) explicitly.
Reject if any required event or label of \(u\) has no witness in \(R\).
For a label \(\lambda\) outside \(u\) that occurs in \(R\), branch
on whether \(\lambda\in U\). If absent, delete from \(R\) all pairs
using it. If present, add it to \(u\) and discard incompatible pairs.
At a leaf all \(L(p)\), \(p\in R\), are contained in \(u\), so any
true union on that branch equals \(u\). The first recursion caches
\(u\), the second caches \((u,R)\), separately for each starting case.
The tests below can reject a branch before its descendants are visited.

\subsection{Separating inequalities}

In this argument \(t\) indexes a column of the table.
For distinct \(i,j\in V\) and \(t\in V\) with \(i\AND t=j\AND t\),
let \(E\) denote the event \(a(i)=a(j)\). Let \(J\) indicate that
the cell \((a(i),b(t))\) is already double in \(u\). Write
\(W_y=\ind_{\{c(i,y)\ne c(j,y)\}}\). At column 3, on \(E\) the two
outputs are different at the same cell, hence \(W_3\ge\ind_E\).
At column \(t\), on \(E\cap\{J=1\}\) the outputs agree at a double
cell, hence \(W_t\le1-\ind_E J\). Since the full columns have the same
law, \(\E W_3=\E W_t\). Consequently
\begin{equation}\label{eq:separate}
             \E\bigl[\ind_E(1+J)-1\bigr]\le0 .
\end{equation}
The transposed inequalities hold as well. For example, \(i=0,j=1\)
allows \(t=2\). At column 3 the two rows must separate when their
long replies agree, whereas at column 2 the required output in both
rows is zero.

For each candidate \(p\in R\), form a vector \(v_p\) of the expressions
inside~\eqref{eq:separate} and their transposes, followed by the balance
terms
\[
 \ind_{\{a(i)=s\}}-\ind_{\{a(0)=s\}},\qquad
 \ind_{\{b(i)=s\}}-\ind_{\{b(0)=s\}}\qquad(i\ne0,\ s\in V).
\]
The balance terms have mean zero. An integer vector \(w\) with
nonnegative coordinates on the inequalities and \(w\cdot v_p>0\)
for every \(p\in R\) rules out a distribution supported in \(R\).
Indeed, the expected dot product would have to be both positive
and nonpositive.

The verifier starts \(w\) at zero. When a dot product is nonpositive
it adds \(v_p\) to \(w\) and clips the inequality weights below at
zero. It tries eight passes at a refinement state and up to 150 more
at a leaf. A rejection requires a fresh check of all signs and every
strict dot product with integer arithmetic. Failure to find weights
leaves the branch for the other tests.

\subsection{Testing assignments of the binary reply}

At a leaf with \(d\) double cells, assign the two bit values to the
two labels in each such cell. Simultaneously flipping the bit at all
cells has no effect, so \(2^{\max(d-1,0)}\) assignments suffice.
Allow either bit at a single-label cell. This relaxation can only add
possibilities.

For each fixed assignment and candidate, list the allowed four-bit
words at each of the four row indices and four column indices. Each
list initially imposes just the bit choices at its four entries.
Repeat the following deletions.
\begin{enumerate}
\item For each row index take the union of its lists over the remaining
candidates. Intersect the four unions and remove all words outside
the intersection from every row list. Do the same for columns.
\item Delete a candidate if any list becomes empty. Discard the
assignment if some required event or label has lost every witness.
\end{enumerate}
A row word occurring with positive probability at one index must occur
with positive probability at every index by Lemma~\ref{lem:table}.
The same holds for columns. Induction therefore preserves every
supported realization for the genuine assignment. All sets are finite,
so the deletions stabilize. A surviving candidate would only satisfy
necessary conditions.

The implementation stores a label \((i,j,z)\) at bit \(16i+4j+z\)
of a 64-bit mask. It tests assignments in parallel using one bit per
assignment in an integer. The complete enumeration gives
\[
\begin{array}{@{}lr@{}}
\toprule
\text{Starting keys} & 20\\
\text{States in the event recursion} & 99{,}895\\
\text{States in the label recursion} & 5{,}181\\
\text{Leaves requiring the bit assignment test} & 67\\
\text{Leaves with a surviving assignment} & 0\\
\bottomrule
\end{array}
\]
Every genuine support would have survived on some branch. This
excludes \((2,2,1)\) and completes the unrestricted five-bit lower
bound.

\section{Restrictions on group decoders}\label{sec:groups}

An arbitrary decoder can choose an unrelated output table at each
value of the shortest reply. A group decoder ties those tables together
by translations. We first exploit this constraint for XOR, where we can
determine the smallest alphabet of a single server. We then treat the
other four groups of order eight.

\subsection{XOR after local maps}

Suppose that for a permutation \(P\) of \(\V\) and arbitrary functions
\(g_i\) of the individual replies,
\begin{equation}\label{eq:xor}
 P(x\AND y)=g_1(M_1)\oplus g_2(M_2)\oplus g_3(M_3).
\end{equation}
The functions \(g_i\) may, for instance, unpack strings of ternary
digits. Fix a server and let \(S\) be the set of its used mapped
values. Our aim is to minimize \(|S|\) for this one server, leaving
the other two alphabets unrestricted. In the proof, \(s\) denotes
the chosen factor's value at the origin of the table.

\begin{proposition}\label{prop:xor}
In~\eqref{eq:xor}, the minimum possible size of \(S\) for
\(\ell=1,2,3\) is \(2,3,6\), respectively.
\end{proposition}

\begin{proof}
Translate \(P\) and one of the other factors to arrange \(P(0)=0\).
Use the chosen server as \(C\) in Lemma~\ref{lem:table}. In a coupled
table its mapped value \(T(x,y)\) satisfies
\[
          P(x\AND y)=A(x)\oplus B(y)\oplus T(x,y).
\]
For \(s=T(0,0)\), put \(f(x)=A(x)\oplus A(0)\) and
\(g(y)=B(y)\oplus B(0)\). Then
\begin{equation}\label{eq:palette}
 P(x\AND y)\oplus f(x)\oplus g(y)\in S\oplus s,\qquad
 f(0)=g(0)=0 .
\end{equation}
Privacy makes every \(s\in S\) possible at \((0,0)\). Thus the same
\(P,S\) must pass~\eqref{eq:palette} for every \(s\), allowing different
offsets \(f,g\) each time.

Here is the exact finite test. Translate \(S\) so that \(0\in S\),
which leaves the family of translated sets unchanged. Apply a common
invertible binary linear map to all values. Scanning \(P(1),P(2),\ldots\)
in order, we may send the first image outside the span of the earlier
ones to the next standard basis vector. This specifies a change of
basis and leaves \(1,1,30\) normalized permutations at the three lengths.

For a fixed permutation and translated set \(K=S\oplus s\), row zero
and column zero force all offsets to lie in \(K\). Initialize a domain
\(D_y=K\) for each \(g(y)\), \(y\ne0\). On choosing \(f(x)=r\in K\)
for the next nonzero row, replace each domain by
\[
          D_y\ \cap\ \bigl(K\oplus P(x\AND y)\oplus r\bigr).
\]
Backtrack if any domain is empty. Once all rows are set, any one
element of each remaining domain works, since columns are independent
conditional on the row choices. This proves exactness of the test for
the necessary condition.

Enumerating sets in increasing size gives the first passing
cardinalities in the following table. The last column counts distinct
tests of a permutation and translated set through the first success.
\[
\begin{array}{crrr}
\toprule
 \ell&\text{Permutations}&\text{First size}&\text{Domain tests}\\
\midrule
 1&1&2&2\\
 2&1&3&7\\
 3&30&6&2{,}973\\
\bottomrule
\end{array}
\]
Attainability follows independently from the one-bit block, the
two-bit block, and their product, assigning the designated server
the first reply in each block. These use \(2,3\), and \(2\cdot3\)
mapped values, respectively.
\end{proof}

In particular, each server needs at least three whole bits at length
three in this class. The statement concerns individual alphabets, so
it does not assert that all three servers can simultaneously attain
the smallest cardinality.

\subsection{All groups of order eight}

Let \(G\) have order eight and identity \(e\). The output map from
\(G\) to \(V_3\) must be surjective, since \(\ones\AND y=y\).
It is therefore bijective. Denote its inverse by \(P\). A total of
eight bits leaves one server with at most two bits, so the set \(S\)
of its used group elements satisfies \(|S|\le4\).

Use Lemma~\ref{lem:table} to make the other two factors functions
of \(x\) alone and \(y\) alone, respectively. Write \(z=x\AND y\).
Again \(s\) denotes the value of the short factor \(T\) at the
origin. Normalize its row and column offsets by right multiplication,
\[
 s=T(0,0),\qquad K_s=Ss^{-1},\qquad
 R_x=T(x,0)s^{-1},\qquad C_y=T(0,y)s^{-1}.
\]
In particular \(R_0=C_0=e\). Both offsets lie in \(K_s\), and every
\(s\in S\) must be possible. If the short factor is last, invert the
whole product and replace \(P\) by its pointwise inverse in \(G\).
It suffices to consider the first and middle positions. In each case
right-multiply \(P\) and the last factor by \(P(0)^{-1}\) to normalize
\(P(0)=e\).

\paragraph{First position.}
Write \(P(z)=T(x,y)A(x)B(y)\). Evaluation on the two axes gives
\[
 T(x,0)=B(0)^{-1}A(x)^{-1},\qquad
 T(0,y)=B(y)^{-1}A(0)^{-1}.
\]
Using \(s=B(0)^{-1}A(0)^{-1}\) we obtain
\begin{equation}\label{eq:first}
 T(x,y)s^{-1}=P(z)B(y)^{-1}A(x)^{-1}s^{-1}
             =P(z)C_yR_x\in K_s .
\end{equation}
We can transpose \(x,y\) in this condition, since their AND is
symmetric, to test the row offset first.

\paragraph{Middle position.}
Write \(P(z)=A(x)T(x,y)B(y)\) and \(h=sB(0)=A(0)^{-1}\).
The axis identities now yield \(R_x=A(x)^{-1}h^{-1}\) and
\(C_y=hB(y)^{-1}s^{-1}\). Thus
\begin{equation}\label{eq:middle}
 T(x,y)s^{-1}=R_x\bigl(hP(z)h^{-1}\bigr)C_y\in K_s .
\end{equation}
Here \(h\) can depend on the realized table. The test permits a
separate choice of \(h\) for each \(s\), keeping the original \(P\)
fixed. For an abelian group the two tests coincide.

\paragraph{Which groups must be tested?}
An element of order eight generates the cyclic group \(C_8\). If
every nonidentity element has order two, inversion is the identity,
so the group is abelian and isomorphic to \(C_2^3\). Otherwise take
an element \(r\) of order four. Its subgroup has index two and is
normal. An element \(t\) outside it conjugates \(r\) to \(r\) or
\(r^{-1}\). Its square lies in \(\langle r\rangle\) and is \(e\) or
\(r^2\), since we already treated order eight. In the commuting case,
replacing \(t\) by \(tr^{-1}\) if necessary gives \(t^2=e\) and the
group \(C_4\times C_2\). In the inverting case, \(t^2=e\) gives the
dihedral group \(D_8\) and \(t^2=r^2\) gives the quaternion group
\(Q_8\). These relations determine the tables on \(r^i t^j\) for
\(0\le i<4\) and \(0\le j<2\).

\paragraph{Exhaustion.}
A common right translation of \(S\) preserves the family
\(\{Ss^{-1}:s\in S\}\). For each size from one through four we thus
retain the least such translate in the group table's order. A common
automorphism applied to every group value preserves both tests.
Enumerate all permutations fixing \(e\) that preserve the group table,
then keep the least representative of each resulting orbit of
bijections \(P\) with \(P(0)=e\). Each orbit has size \(|\Aut(G)|\)
because \(P\) is onto.

One pair \(P,S\) must work for every origin \(s\in S\). The offsets
may change with the origin. For each \(P,S\) and factor position
we test the required translations until one fails. In the first
position, after transposition, a row
choice \(r\in K_s\) retains the column values \(c\in K_s\) satisfying
\(P(x\AND y)rc\in K_s\). In the middle position, fix a conjugate
\(Q=hPh^{-1}\) for the entire table and retain those satisfying
\(rQ(x\AND y)c\in K_s\). As in Proposition~\ref{prop:xor}, nonempty
column domains after the last row are sufficient for the fixed table
test. A middle-position translation fails only if every conjugate fails.
The enumeration gives the following counts.
\[
\begin{array}{@{}lrrrr@{}}
\toprule
 G & |\Aut(G)| & \text{Representatives of }P
   & \text{Positions tested} & \text{Survivors}\\
\midrule
 C_2^3        &168&30     &1&0\\
 C_8          &4  &1{,}260&1&0\\
 C_4\times C_2&8  &630    &1&0\\
 D_8          &8  &630    &2&0\\
 Q_8          &24 &210    &2&0\\
\bottomrule
\end{array}
\]
Thus no group of order eight permits a factor with at most four used
values. This argument relies on the factorization through \(G\).
An unrestricted table on triples need not satisfy either
\eqref{eq:first} or~\eqref{eq:middle}.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
The projection bound and Section~\ref{sec:five} exclude downloads
below three and six bits for one and two ANDs, respectively. The
group test excludes eight bits for three ANDs in the stated class.
The one-bit block, the two-bit block and their product achieve the
three upper bounds by XOR. The two remaining unrestricted splits at
length three are exactly those listed after Lemma~\ref{lem:projection}.
\end{proof}

\section{Scope of the computation}\label{sec:verification}

Theorems~\ref{thm:upper}, \ref{thm:exact} and~\ref{thm:main}
have analytic proofs. The exhaustive steps in
Theorem~\ref{thm:finite} exclude the last five-bit split and the
order-eight group factorizations. The tests below distinguish
these exclusions from finite checks of the constructions.
Run \texttt{python3 -I -B -W error verify.py} beside the manuscript
source. The verifier first checks its own file and the adjacent
source against fixed digests. The finite computations use only
standard-library integer and rational arithmetic.

\paragraph{Lower bounds.}
Adding the coefficient vectors for the three cuts in~\eqref{eq:cut}
certifies the Shannon lower bound. At lengths one through three
all monotonicity and submodularity inequalities are checked on
the rank witnesses. Enumerating partitions in order of first
occurrence of each class evaluates~\eqref{eq:projection}.
In the five-bit search every separating certificate is checked before
rejection, and every remaining bit assignment must fail. The group
tests verify the group laws, construct the automorphisms and search
the row and column domains. The XOR minimum in
Proposition~\ref{prop:xor} is checked separately from the order-eight
exclusion.

\paragraph{Vector scheme with fair coins.}
Direct enumeration covers all 64 one-coordinate and \(16{,}384\)
two-coordinate executions. It checks every output, compares full
view histograms across inputs and compares reply histograms at
equal outputs. A separate decoder test covers every legal first
code and every pair of helper strings at lengths \(1,2,3,6\).

At length six the decoder test has \(27\cdot64^2\) cases.
It justifies grouping helper pairs by their XOR. For each input and
block, counting tapes by first digit and helper XOR gives the weight
of each block event. Independence makes the weight of a triple of
events the product of the three counts. Each of the \(110{,}592\)
nonempty classes gives the required output. Their weights sum to
\(2^{30}\) separately for each of the \(2^{12}\) input pairs.
Thus the check accounts for \(2^{42}\) executions without looping
over all full tapes.

\paragraph{Scalar scheme with fair coins.}
All \(16\cdot2^{16}\) executions on two gates and all \(1{,}024\)
on the final gate enter the view and reply histograms directly.
The length-three test covers packing with the high bit. At length
six, products of the block histograms account for \(2^{48}\) tapes
per input and hence \(2^{60}\) executions. In the threshold extension
the assignment test covers every ordered pair of indices for
\(1\le t\le5\). Correctness at arbitrary thresholds follows from
the algebraic argument of Section~\ref{sec:helpers}.

\paragraph{Signed sharing.}
Each full block uses the first \(s\) field elements in coefficient
order. For nine elements the test uses
\(\Field_3[T]/(T^2+1)\), writing \(a+3b\) for \(a+bT\) in the
enumeration. The polynomial has no root in \(\Field_3\).
The following counts include all nonempty coalitions of size at most
\(t\) and all distinct reply tuples across inputs.
\begin{center}
\begin{tabular}{@{}crrrrr@{}}
\toprule
\((s,t)\)& \(q\)& Gates & Input pairs & Coalitions & Replies\\
\midrule
\((2,1)\)&3&1&4&2&9\\
\((3,1)\)&3&2&16&3&27\\
\((3,2)\)&3&1&4&6&27\\
\((4,2)\)&9&4&256&10&6,561\\
\((5,2)\)&9&6&4,096&15&59,049\\
\((5,3)\)&9&4&256&25&59,049\\
\bottomrule
\end{tabular}
\end{center}

The reply counts are small enough for direct decoding. The number
of tapes is much larger. To count them exactly, let \(B=q^t\) be
the number of masks and \(L=r(s-t)\) the number of gates. For each
coalition and bit position the two input values give identical view
histograms, including the common sign when present. Their products
give the full view law because the encoders use separate tapes.
For each sign and bit the test enumerates all masks, applies the
local multiplication and interpolates. It verifies a fixed data
shift and a permutation of the mask set, as well as the field
operations and every translation of the mask set by a mask.
Thus the sum of two independent uniform
masks has exactly \(B\) preimages per mask. By induction the sum of
\(2L\) such masks has \(B^{2L-1}\) preimages per mask.

For each input pair and sign pattern, each mask at the resulting
data shift receives this multiplicity. The resulting laws agree at
equal outputs and with the simulator. Expanding each distinct shift
into all its masks checks that no two bins give the same reply
tuple and that every tuple decodes correctly. The total weight is
\(2^L B^{2L}\) per input. These are exact checks of correctness,
coalition privacy and output-only privacy for the six blocks listed.

For \((3,1)\) a separate direct loop checks all \(16\cdot324\)
executions against these laws. At length three the program tests
all \(6^3=216\) legal triples after appending the final high bits.
For six gates it checks all
\(27^3=19{,}683\) legal packed triples. Across \(4{,}096\) inputs
there are \(3{,}176{,}523\) nonempty input/reply bins with total
weight \(324^3\) per input. Each weight is a product of the counts
on the three independent blocks.

\paragraph{What remains open.}
When \(s>2t\), the bounds leave a gap. At \((3,1)\) we know
neither the exact capacity nor the optimal cost of six gates.
For three gates the unrestricted splits \((3,3,2)\) and \((4,2,2)\)
both pass the necessary tests for the padded eight-bit budget.
Whether either is feasible remains open here. The tests give no
protocol and leave open the possibility of shorter downloads.
The group exclusions use a factorization that arbitrary decoders
need not admit.

\appendix
\section{One-client finite blocks}\label{app:pair}

The cut at \((3,1)\) gives a binary lower bound of
\(\ceil{3\ell/2}\). We attain it with independent pair encoders
supporting any public gate per pair. The two-bit block suffices for
the cost. The four-bit block illustrates a different, nonlinear
reconstruction at the same rate.

\paragraph{One pair.}
Write \(w=x_i+2y_i\) and let \(\oplus\) on these indices be bitwise
XOR. Fix a destination \(J\in\{2,3\}\) and work modulo \(q=2\) or
\(4\). Draw a uniform two-bit \(h\) and independently a uniform triple
\(u\) of residues. Put \(b=w\oplus h\) and
\(e(h)=(\ind_{\{h=1\}},\ind_{\{h=2\}},\ind_{\{h=3\}})\).
Send server \(i\) the pair
\[
       (b,v_i),\qquad v_i=u+\ind_{\{i=J\}}e(h).
\]
For fixed \(w\) this is a bijective transformation of \((h,u)\) at
each server, proving privacy. Differences of the triples recover
\(e(h)\), hence \(h,w\). For a Boolean truth table \(f\), compute
\[
 L_i=\sum_{j=1}^3\big(f(b\oplus j)-f(b)\big)(v_i)_j
                   +\ind_{\{i=J\}} f(b)\pmod q .
\]
The shift at \(J\) contributes exactly \(f(b\oplus h)-f(b)\),
including at \(h=0\). Thus \(L_i=U+\ind_{\{i=J\}}f(w)\) for the
common value \(U\) outside \(J\). If \(f\) is nonconstant at least one
coefficient is \(1\) or \(-1\) at every \(b\), so \(U\) is uniform.
For a constant gate \(U=0\). In either case the output suffices
to simulate the replies for this gate.

\paragraph{Blocks of two and four pairs.}
Use two independent encoders with \(q=2\), assigning destinations
2 and 3. Each server sends the sum of its two values. The three
replies are \((U,U+z_0,U+z_1)\) for the two desired results and
a common residue. Their differences recover both bits. For a final
unpaired gate take \(J=2\) and download only the replies at servers
1 and 2. This proves the exact cost \(3\lfloor\ell/2\rfloor+
2(\ell\bmod 2)=\ceil{3\ell/2}\).

For four gates, let \(l_i\) be the analogous sum for the first two
gates modulo 4 and \(h_i\) that for the last two modulo 2. Server \(i\)
sends \(l_i+2h_i\bmod 4\) in two bits. Since doubling embeds the
additive group modulo 2 into that modulo 4, the triple is
\[
 (A,B,C)=(U,U+z_0+2z_2,U+z_1+2z_3)\pmod4 .
\]
Read the digits of \(B-A,C-A\) modulo 4. For AND, \(U\) is uniform,
so every triple occurs for some input. If an injective output encoding
were an XOR of local maps \(g_i\), incrementing all three arguments
modulo 4 would preserve the output. Thus the XOR of their differences
\(g_i(a+1)\oplus g_i(a)\) would vanish for all triples. Varying just
one argument makes each difference constant, implying
\(g_i(a+2)=g_i(a)\). But incrementing \(B\) alone by two changes
the result, a contradiction.

The verifier tests every single truth table, mask and destination,
then all pairs of AND tapes per layer. It compares view and reply
histograms exactly. Combining the two layers at their recorded
multiplicities gives \(2{,}048\) bins covering \(2^{34}\) executions,
including all \(64\) possible transmitted triples.

\section{\texorpdfstring{F\kern0.04em u}{Fu}rther restrictions on XOR and small groups}\label{app:restricted}

This appendix specifies the auxiliary finite tests in the verifier.
Their hypotheses matter because the signed decoder escapes the XOR
and small-group conditions.

\subsection{One compressed XOR factor}

Suppose the output itself is the XOR of three locally mapped replies
without an output permutation. By Lemma~\ref{lem:table} the tested
factor in a coupled table has the form
\[
 T(a,c)=(a\AND c)\oplus F(a)\oplus G(c),\qquad a,c\in V_k .
\]
Let \(s_k\) be the minimum size of its image. Pairing coordinates
by Section~\ref{sec:block} gives the upper bound
\(3^{\lfloor k/2\rfloor}2^{k\bmod2}\).
For blocks with two full \(k\)-bit helpers the limiting rate after
packing an alphabet of size \(b\) is \(k/(2k+\log_2 b)\). To exceed
\(47/125=0.376\) one needs \(b^{47}<2^{31k}\).

\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\(k\)&1&2&3&4&5&6\\
\midrule
Largest \(b\) passing the strict test&1&2&3&6&9&15\\
Lower bound on \(s_k\)&2&3&6&9&11&17\\
Paired construction&2&3&6&9&18&27\\
\bottomrule
\end{tabular}
\end{center}

Translating the image allows \(F(0)=G(0)=0\). For a proposed
image set \(S\) containing zero, the row difference at \(\ones\)
and zero forces \(S\oplus S=V_k\). This settles \(k=1\).
For \(k=2,3,4\) enlarge any smaller counterexample to a set of
size \(2,5,8\), respectively. Up to simultaneous coordinate
permutations there are \(2,10,365\) sets to test. The row-domain
search of Proposition~\ref{prop:xor} with identity permutation and
\(K=S\) rejects all of them. The program also enumerates the paired
construction's images through \(k=6\).

\paragraph{A rank certificate.}
On \(S\) retain a basis of the restrictions of the real characters
\(\chi_I(z)=(-1)^{\sum_{i\in I}z_i}\) by greedily accepting independent
ones in order of cardinality and then binary mask. The full character
matrix is orthogonal up to scaling, so the retained family
\(\mathcal D\) has size \(|S|\). It is downward closed. If \(J\)
was skipped, multiply its earlier expansion by \(\chi_{K\setminus J}\)
for \(K\supseteq J\). A term \(I\) becomes
\(I\mathbin{\triangle}(K\setminus J)\), either smaller than \(K\)
or earlier at the same size because adding disjoint common bits
preserves the mask order. Thus \(K\) is skipped too.
The empty set and all singletons are retained. Indeed \(S\oplus S=V_k\)
forces the rows \((1,z)\) for \(z\in S\) to span over \(\F\).
A nonzero minor modulo two remains nonzero over the reals, and
replacing each bit column by one minus twice that column preserves
independence.

The matrix \((\chi_I(T(a,c)))_{a,c}\) has rank \(2^{|I|}\) over
the reals. The offsets only change row and column signs, leaving
a character matrix on the selected bits with repetitions. Expanding
the full character in the retained basis and using rank subadditivity
gives
\[
       2^k\le\sum_{I\in\mathcal D}2^{|I|}
                \le|\mathcal D|^{\log_2 3}.
\]
For the last inequality split a downward-closed family by its last
coordinate. If the two section sizes are \(a\ge b\), induction gives
at most \(a^\alpha+2b^\alpha\le(a+b)^\alpha\) with
\(\alpha=\log_2 3\). For \(b>0\) use that
\((u+1)^\alpha-u^\alpha\) increases from 2 for \(u\ge1\).
The empty family, dimension zero and \(b=0\) are immediate.
For \(k=5\) with \(|\mathcal D|\le10\) and \(k=6\) with
\(|\mathcal D|\le16\), the verifier finds respective maximum
weights of 31 and 61.
It starts with the empty set and all singletons, adds sets in size
order only when all immediate subsets are present, and omits a
\(j\)-set if the \(2^j+k-j\) places required by its subsets and the
outside singletons exceed the budget. These maxima are below
\(2^k\), proving the last two lower bounds.

\paragraph{The role of auxiliary shares.}
In unaugmented replicated three-piece binary sharing, set the third
piece of every bit to zero. Every choice of the two other vectors
\(p,q\) occurs across inputs. One server sees both, and the other
two see only one vector each. A local XOR decomposition forces
the first mapped factor to be the polarization of the \(k\) ANDs
plus row and column offsets. Swapping the two column bits per gate
turns each cross term into a two-bit inner product. The same rank
calculation now gives \(4^{|I|}\). If a word \(b\) is missing, the
identity
\(\sum_I\chi_I(b)\chi_I(z)=2^k\ind_{\{b=z\}}\) on the image
expresses the full character in terms of proper subsets. It would
follow that \(4^k\le5^k-4^k\), false for \(k=1,2,3\).
The program also checks the two-gate table directly. The masked
products of Section~\ref{sec:scalar} remove this restriction.

A related finite test chooses four periods \(m_i\in\{2,4\}\), a
vector \(p\) of residues and a step \(d\in\bits^4\). It asks whether
two-bit maps \(F,G\) can satisfy
\(H(d)\oplus F(p)\oplus G(p+d)\ne0\) on every edge, reducing each
coordinate modulo its period. After exchanging gates or arguments
within gates, the cases are \(2222,4222,4422,4242,4442,4444\)
in gate order. Only the last two pass. The verifier fixes \(F(0)=0\)
by simultaneous translation, propagates each assigned value by deleting
the unique forbidden value across each incident edge, and branches
over every remaining value at an unassigned vertex. This tests only
the stated finite choice of periods.

\subsection{A pair of small factors in a group of order four}

For two ANDs and a decoder factoring through a single group of order
four, the minimum product of the three mapped alphabet sizes is
\(48\) over that class. The group is either cyclic or two-bit XOR,
since in the absence of an element of order four inversion is the
identity and forces commutativity. Write the group additively and
normalize the inverse output bijection by \(P(0)=0\). In the coupled
table for any tested factor the difference between row 3 and row 0
runs over the group. At most two symbols give at most three
differences, so each factor has at least three symbols.

Suppose two factors have only three symbols. Translate them to omit
zero, negate the second and absorb the constants into the third.
Lemma~\ref{lem:family} gives, for each \(x\),
\[
       P(x\AND y)=p(y)-q(y)+c ,
\]
where \(p,q\) take only nonzero values and the three separate
marginal laws of \(p,q,c\) are independent of \(x\). For
\(h=p-p(0)\) and \(L_x(y)=P(x\AND y)\) we have
\(q-q(0)=h-L_x\). At \(x=0\) the two normalized maps have the
same law. Hence the law of \(h\) is invariant under all translations
\(h\mapsto h-L_x\), making it uniform within each positive orbit
of the \(4^3\) maps with \(h(0)=0\).

For each \(h\) let \(D_h=\{a:h(y)+a\ne0\text{ for all }y\}\).
Discard an orbit \(O\) if any \(D_h\) is empty. Otherwise compute
\[
 l=\#\{h\in O:|D_h|=1\},\qquad
 u_x=\#\{h\in O:D_h\cap D_{h-L_x}\ne\varnothing\}.
\]
Since \(c=0\) exactly when \(p(0)=q(0)\), the conditional probability
of this event on \(O\) is at least \(l/|O|\) at \(x=0\) and at most
\(u_x/|O|\) at any \(x\). For both groups and every one of the six
labelings fixing zero, the finite enumeration gives \(u_3\le l\).
The unconditional probability is independent of \(x\). The orbit
weights are also fixed, so every positive orbit has \(u_3=l\) and
both bounds are attained there. In the cyclic case all tied orbits
also have \(u_1=u_2=l\), forcing both additional upper bounds.

To test the ties keep two copies of \(D_h\), one for each constant.
At \(x=0\) require equality exactly at singleton domains. At each
upper bound used, require equality exactly when the original domains
at \(h,h-L_x\) intersect. Delete any value without a partner meeting
this condition in the opposite copy. Repeat until stable. Because
the whole-map marginals are fixed, a supported constant must always
have a partner in each comparison. The verifier finds an empty
domain in every tied orbit. Thus at most one factor can have size
three. The XOR construction with sizes \(3,4,4\) attains \(48\).

\section*{Formalization}
A companion Lean~4 library (Lean~4.35.0 and Mathlib, independently replayed by \texttt{leanchecker}, exported with \texttt{lean4export}, and checked by stock \texttt{nanoda\_bin} using only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) formalizes all twelve numbered results of this manuscript: Theorems~\ref{thm:upper} (\texttt{HSS.upper}), \ref{thm:exact} (\texttt{HSS.exactCapacity}), \ref{thm:main} (\texttt{HSS.fairCoin}), and~\ref{thm:finite} (\texttt{HSS.smallDownloads}); Lemmas~\ref{lem:family} (\texttt{HSS.family}), \ref{lem:mask} (\texttt{HSS.maskMDS}), \ref{lem:table} (\texttt{HSS.table}), and~\ref{lem:projection} (\texttt{HSS.projection}); Propositions~\ref{prop:cuts} (\texttt{HSS.cuts}), \ref{prop:lp} (\texttt{HSS.shannonLP}), and~\ref{prop:xor} (\texttt{HSS.xorMinimum}); and Corollary~\ref{cor:dary} (\texttt{HSS.dary}).

In the formalization, client sharing laws are represented by discrete probability mass functions (\texttt{PMF}) over unrestricted discrete share spaces, so almost-sure correctness coincides with correctness on every supported execution, while server replies occupy fixed-length binary word spaces (finite reply alphabets). In \texttt{HSS.fairCoin}, the three-server family is quantified over all positive input lengths \(n = 2m + r > 0\) with \(r \in \{0, 1\}\), and \texttt{HSS.smallDownloads} quantifies over all finite groups of order eight (\texttt{Fintype} instances of cardinality \(8\)). Lean proves the finite exclusions using its own certificates and arguments. The Python verifier \texttt{verify.py} checks the enumerations separately. The release documentation maps the theorems to the Lean declarations and explains how to reproduce the checks.

\section*{Author contributions}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}